\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Kezhuo Yang and Xiaobin Ma},pdftitle={Topological degree and discrete existence in dual Minkowski problems}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\newcommand{\Sph}{S^{n-1}}
\newcommand{\HH}{\mathcal H}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathcal C}

\newcommand{\dd}{\,d}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Topological degree and discrete existence\\[3pt]in dual Minkowski problems\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\href{https://orcid.org/0009-0008-8261-0596}{\textbf{Kezhuo Yang}} &
\href{https://orcid.org/0009-0009-4551-1916}{\textbf{Xiaobin Ma}}\\[2pt]
{\small Shanghai Jiao Tong University} &
{\small South China University of Technology}
\end{tabular}\\[6pt]
{\small Preprint \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
We study when prescribed normal masses are realized by a polytope.
Without a symmetry constraint, positive data on positively spanning
directions in general position admit a solution of the dual
Minkowski problem for every $q>0$. We give a sufficient condition
on essential subspaces for dependent directions and extend the
argument to $0\le p<\min(1,q)$. For opposite pairs and symmetric
solutions above the critical index, the degree of the negative
gradient is one minus the Euler characteristic of the order
complex of heavy flats, provided no proper flat is at threshold.
In general position we obtain a binomial formula under a weaker
nonresonance hypothesis. A compactness argument converts the
finite calculation to an existence criterion for arbitrary
nonresonant even laws. We also treat cone chord measures.
\end{abstract}

\section{Two degree problems for normal data}

Can one assign the mass of each outer normal independently of
the others? Requiring central symmetry changes this question even
when opposite normals carry equal masses. We use different
coordinates for the two problems. In Theorem~\ref{nonsym}
we vary ordinary facet areas and the position of the origin.
In Theorems~\ref{degreeeven} and \ref{th:deg} we instead vary
slab widths and keep track of the configurations at infinity.
In the latter setting the degree can vanish or grow arbitrarily
large. Our convention counts shapes in fixed coordinates.

Let $n\ge2$ and let $K$ contain the origin in its interior.
We prescribe a finite positive measure and normalize its total
to one unless we explicitly use a different mass convention.

Write $h_K$ and $\rho_K$ for the support and radial functions
of $K$ and $N_K$ for its almost everywhere defined outer unit
normal. If $w$ is even, nonnegative, locally integrable and
homogeneous of degree $q-n$, $q>0$, set
\begin{equation}\label{normal}
 \M_w(K)=\int_K w(x)\,dx,\qquad
 \C_w(K)=(N_K)_\#\big(\langle x,N_K(x)\rangle w(x)
                     \,d\HH^{n-1}|_{\partial K}\big).
\end{equation}
The total mass of $\C_w$ is $q\M_w(K)$ by radial integration.
Write $\sigma(E)=\sigma(E\cap\Sph)$ for subspaces of the normal
space. When $w(x)=|x|^{q-n}$, $\C_w=n\widetilde C_q$ in the
convention of Huang, Lutwak, Yang and Zhang \cite{HLYZ}. In
particular, we use the unit sphere with its usual area measure
and no probability normalization in $\widetilde C_q$.

For $w(x)=|x|^{q-n}$ the $L_p$ data are
$d\widetilde C_{p,q}=h_K^{-p}d\widetilde C_q$.
Multiplication of $K$ by a scalar $t>0$ scales these data
by $t^{q-p}$. We will also use a second normal measure.

For chords set $\alpha=s-n-1>0$. Up to a constant depending
only on $s,n$, the chord integral is
\begin{equation}\label{double}
      J(K)=\int_{K\times K}|x-y|^\alpha\,dx\,dy .
\end{equation}
This follows by polar integration in $y-x$ and integrating
the two endpoints along a chord, or from \cite{LXYZ,LWZ}.
The cone chord measure divided by its total is the
logarithmic support variation of $J$ divided by $(2n+\alpha)J$,
by \cite[(1.19)--(1.20) and the chord variation formula]{LXYZ}.
Indeed, varying the two copies gives two identical boundary
integrals with weight $\int_K |x-y|^\alpha\,dy$.

\section{Discrete data without symmetry}\label{sec:non}

In this section the origin is in the interior, and no symmetry
is assumed. Use distinct unit normals $u_1,\ldots,u_N$ positively
spanning $\R^n$, so they are in no closed hemisphere. Call a
proper nonzero subspace $E$ essential if the listed normals
in $E$ positively span $E$. In general position every $n$ normals
are independent, so there is no such subspace. Given positive
masses $b_i$ of sum one, put $b(E)=\sum_{u_i\in E}b_i$.

\begin{theorem}[Discrete existence without symmetry]\label{nonsym}
Suppose $q>0$ and $0\le p<\min(1,q)$. If
\begin{equation}\label{essential}
        b(E)<\frac{\dim E}{\max(n,q)}
              \quad\text{for every essential subspace }E ,
\end{equation}
there is a polytope whose normalized $\widetilde C_{p,q}$ has
exactly the given normals and masses. Any prescribed positive
total is obtained by dilation. In particular every choice of
positive masses works in general position, for every $q>0$
when $p=0$. The absolute degree in the coordinates below is one.
\end{theorem}

At $p=0,q=n$ the strict essential-subspace existence theorem
is classical \cite{BHZ}. For $p=0$ and general $q>0$,
Monahan \cite[Theorems 1.2 and 1.3]{Mon} uses degree theory for
diamond configurations and certain planar configurations.
We use instead the ordinary facet areas as shape coordinates
and vary the choice of origin separately. This permits an
explicit degree computation. We give first the compactness
argument that also covers configurations with dependencies.

\subsection{Which facets survive collapse?}

Consider polytopes $K_j$ containing zero, with the fixed
facet list, rescaled to circumradius one about zero. Pass to
convergent supports $h_{ij}\to h_i$ and a Hausdorff limit $P$.
It is the intersection of the limiting halfspaces, even if it
has smaller dimension. Indeed every contraction by a factor
less than one of a point in the intersection is eventually
feasible, since the bounds tending to zero are nonnegative.
Suppose $P$ spans $F$ of dimension $r<n$ and put $E=F^\perp$,
$d=n-r$. We have $r\ge1$. Facets with normals outside $E$ are
strictly inactive at every relative interior point of $P$.
The normals in $E$ must positively span $E$, since otherwise a
small displacement from such a point into $E$ would remain
feasible. Thus $E$ is essential.

In coordinates $(z,y)\in E\oplus F$ let $C_j$ be the body
in $E$ cut out by the constraints with $u_i\in E$. It shrinks
to zero. Every fiber
\[
 P_j(z)=\{y\in F:z+y\in K_j\},\qquad z\in C_j
\]
contains any fixed compact subset of $\operatorname{relint}P$
eventually, uniformly in $z$. Along every sequence $z_j\in C_j$
its indicators converge almost everywhere to that of $P$ in
$F$, by the other constraints. In particular $C_j$ is the
actual projection for large $j$. For any $i$ outside $E$ the
area of facet $i$ is $O(|C_j|)$, since the pyramid from a fixed
relative interior point of $P$ to that facet has height bounded
below and volume at most $|K_j|=O(|C_j|)$.

Let $q_j\to q_*>0$ and write $w_j(x)=|x|^{q_j-n}$.
If $q_*>d$, uniformly in $z\in C_j$,
\begin{equation}\label{fiberlim}
  \int_{P_j(z)} w_j(z+y)\,dy\longrightarrow
               c_*=\int_P |y|^{q_*-n}\,dy\in(0,\infty).
\end{equation}
This follows by dominated convergence along arbitrary sequences,
using $|z+y|\ge |y|$ and an exponent strictly above $-r$.
If $q_*\le d$ the left side tends uniformly to infinity by
Fatou, since $P$ contains a truncated $r$-dimensional cone
of positive solid angle with vertex zero. Consequently
\begin{equation}\label{collapse}
 \begin{split}
 \M_{w_j}(K_j)&=(c_*+o(1))|C_j|,\\
 \C_{w_j}(K_j,E)&=(c_*+o(1))d|C_j|
 \end{split}
 \qquad(q_*>d).
\end{equation}
For the second identity integrate over $\partial C_j$ using the product area element on the cylinder over this boundary. At regular points on that cylinder the normal is in $E$, and all regular points with normal in $E$ lie there. Now use the divergence theorem in $E$.
For $q_*\le d$ both ratios to $|C_j|$ tend to infinity.

\subsection{Facet areas and a reference map}

Let
\[
  \mathcal A=\{a_i>0:\ \sum a_i=1,\ \sum a_i u_i=0\}.
\]
It is a nonempty relatively open polytope of dimension $N-n-1$.
By the classical Minkowski existence and uniqueness theorem
\cite{Sch}, each $a\in\mathcal A$ determines a unique polytope
$P(a)$ with centroid zero and facet areas $a_i$. Write its
support numbers as $H_i(a)$. These depend continuously on $a$
also at boundary points of $\overline{\mathcal A}$ where the
positive entries still span. For completeness, if $R$ is its
circumradius about zero, the pyramid formula and the
isoperimetric inequality give
\[
 R\min_{|v|=1}\sum_i a_i\langle v,u_i\rangle_+
   \le \sum_i a_i H_i(a)=n|P(a)|\le C_n .
\]
The minimum stays positive at a spanning balanced limit and
$R$ is bounded below by surface area monotonicity. The volumes
therefore stay positive. Blaschke selection, continuity of
surface area measure and uniqueness give the claimed continuity.
Nonspanning limits require a separate argument, since a
polytope of fixed surface area can collapse even at bounded
radius.

For $0\le t\le1$ let
\[
  H_i^t=1-t+tH_i(a),\qquad
  P^t(a)=\{x:\langle u_i,x\rangle\le H_i^t\}.
\]
Parametrize interior points $x$ of $P^t(a)$ by $v$ in the open
unit ball via radial scaling from zero, with $v=0$ mapped
to zero. For fixed interior $a$ this parametrization extends
continuously to the closed ball, jointly with $a,t$ locally.
Define a map into the open probability simplex by
\begin{equation}\label{degree0}
   B_i^t(a,v)=
     \frac{a_i(H_i^t-\langle u_i,x\rangle)}
          {1-t+t n|P(a)|}.
\end{equation}
At $t=1$ it is the ordinary normalized cone measure of $P(a)-x$.
At $t=0$ this is a homeomorphism. Indeed the inverse at $b$
is given by the unique maximizer of the strictly concave function
\[
         x\longmapsto\sum_i b_i\log(1-\langle u_i,x\rangle)
           \qquad(x\in\operatorname{int}P^0),
\]
followed by $a_i=b_i/(1-\langle u_i,x\rangle)$.
The objective tends to minus infinity at the boundary, and
its first-order equation gives balance. This also gives
$\sum a_i=\sum b_i=1$. The inverse is continuous by strict
concavity and local uniform exclusion of the boundary.

We verify that the inverse image of $b$ cannot escape during
this homotopy. If $a$ tends to a spanning limit, a zero
component of $a$ or a boundary value of $v$ makes some target
component vanish. Otherwise pass to a sequence of nonspanning
limit areas, write $P_j=P(a_j)$, $V_j=|P_j|$, and rescale
by radii $R_j$ to obtain a collapsed limit as above. The
fixed surface area gives a lower bound for $R_j$ and
the normalized limit cannot have interior, by continuity of
the normalized surface area measure. Use $E$ from that collapse.
Applied at $q_*=n$, \eqref{collapse} and the area estimate give
\[
  \sum_{u_i\in E} a_{ij}H_i(a_j)=(d+o(1))V_j,\qquad
  \sum_{u_i\notin E}a_{ij}=O(V_j/R_j)=o(1).
\]
Here $V_j/R_j\to0$ since $R_j$ is bounded below, the volumes
are bounded, and they tend to zero on bounded collapsing
subsequences. By balance,
$|\sum_{u_i\in E}a_{ij}u_i|=O(V_j/R_j)$.
Positive spanning in $E$ and the defining bounds give
$|\pi_E x_j|\le C(1-t_j)+t_j o(R_j)$.
Thus the numerator summed over $E$ in \eqref{degree0} is
\[
 (1-t_j)(1+o(1))+t_j(d+o(1))V_j .
\]
Dividing by the denominator gives a limiting lower bound $d/n$,
contrary to \eqref{essential}. This proves the required
compactness for the first homotopy.

\subsection{Changing both indices}

Keep $P(a)-x$ at $t=1$ and move $(p',q')$ linearly from $(0,n)$
to $(p,q)$. Use the probability vector proportional to
\begin{equation}\label{facets}
       h_i^{1-p'}\int_{\text{facet }i}|y|^{q'-n}
                                \,d\HH^{n-1}(y)
\end{equation}
where $h_i$ now denotes the support of the translated polytope.
This map is continuous in the interior by the facet formula.
For a full-dimensional limit with zero possibly on the boundary,
a facet tending through zero has vanishing contribution. Indeed,
integrating over its containing hyperplane inside a fixed ball
gives the bound
\[
  C h_i^{1-p'} (1+|\log h_i|)\max(1,h_i^{q'-1}) \longrightarrow0
\]
for small $h_i$, uniformly since both $1-p'$ and $q'-p'$
stay positive by a fixed margin. A disappearing facet at
positive distance also contributes zero. Some facet stays of
positive area and positive distance by the pyramid formula.
Hence a positive target cannot be reached at this boundary.

In case of collapse normalize the translated bodies to radius
one and take $p'\to p_*$, $q'\to q_*$. There is an outside
facet whose support has a positive limit since the limit
contains a nonzero point and the normals positively span.
Its entry in \eqref{facets} is $O(|C_j|)$. If $q_*\le d$,
the sum over $E$ divided by $|C_j|$ tends to infinity by
\eqref{collapse} and $h_i^{-p'}\ge1$. The same happens if
$q_*>d$ and $p_*>0$, since all $E$ supports vanish. Both
possibilities contradict positivity of the target.

It remains that $q_*>d$, $p_*=0$. On $E$ the sum is at least
$(d c_*+o(1))|C_j|$. Off $E$, the factors $h_i^{-p'}$ change
the sum by $o(|C_j|)$. For clarity, this is immediate at
positive limiting supports. For a vanishing outside support $h$,
slice the facet over $C_j$. Its normal has fixed nonzero
$F$-component, so the Jacobian is bounded. In the remaining
$r-1$ coordinates along the slice the distance to zero dominates
both $h$ and the radius in those coordinates, by choosing the
nearest point in each slice plane as origin. Polar integration
bounds its entry divided by $|C_j|$ by
\[
       C h^{1-p'}(1+|\log h|)\max(1,h^{q'-d-1})=o(1).
\]
For $r=1$ use the pointwise bound on the zero-dimensional
slice. This estimate also holds without $h^{-p'}$.
Thus the limiting mass fraction on $E$ is at least $d/q_*$
by \eqref{collapse}, again contradicting \eqref{essential}.

The two homotopies have compact inverse images of the fixed
positive target in $\mathcal A\times B^n_{\rm open}$ times
their parameter intervals. By excision we may compute Brouwer
degree on a relatively compact open subset containing these
preimages. Domain and target have dimension $N-1$. Homotopy
invariance and the initial homeomorphism give absolute degree
one, hence existence. The scaling exponent is $q-p>0$.
This proves Theorem~\ref{nonsym}.

\subsection{Angular densities and an extension to chord data}

Theorem~\ref{nonsym} also holds with the radial integrand
$\rho_K^q$ multiplied by any fixed continuous positive angular
function $\psi$, without evenness. In \eqref{facets} use
$|y|^{q'-n}\psi_t(y/|y|)$, where $\psi_t=1-t+t\psi$
in the second homotopy. The bounds above change by uniform
constants only, and the same angular factor enters both limits
in \eqref{collapse}. This includes positive continuous radial
functions of star bodies raised to the power $n-q$. In the
absence of essential subspaces the argument also works for
$p<0$ since collapse cannot occur and the full-dimensional
boundary estimate still tends to zero.

For a second application consider $s=n+1+\alpha$, $\alpha>0$.
With no symmetry imposed, positive prescribed cone chord data
on the listed directions have a solution if
\begin{equation}\label{essentialchord}
              b(E)<\frac{2\dim E}{2n+\alpha}
                   \quad\text{for every essential subspace }E .
\end{equation}
For comparison, Guo, Xi and Zhao \cite[Theorem 1.2]{GXZ}
proved discrete existence in general position for all $s>0$.
Here the condition also treats dependent configurations.
To see this, use the same first homotopy. In the second one
replace the radial weight by
$W_j(x)=\int_{K_j}|x-y|^{\alpha_j}dy$ with $0\le\alpha_j\le\alpha$,
starting at zero exponent, and put $p'=0$. In a full-dimensional
limit this weight stays bounded above and below uniformly on
the normalized bodies. In a collapsed limit as above, if
$\alpha_j\to\alpha_*$, then for every $x_j\in K_j$ tending to
$x$,
\[
   \frac{W_j(x_j)}{|C_j|}
        \ \longrightarrow\ \int_P |x-y|^{\alpha_*}\,dy .
\]
This follows by slicing over $C_j$ and dominated convergence,
as the limit slice has dimension $r\ge1$ and the point $x$
is null even when $\alpha_*=0$. Thus the integral on $K_j$
divided by $|C_j|^2$ tends to the positive integral on $P^2$,
and the boundary contribution on $E$ divided by $|C_j|^2$
tends to $d$ times that same integral by the wall calculation.
There are two boundary copies in the first variation.
Consequently the normalized fraction on $E$ tends to
$2d/(2n+\alpha_*)$, contradicting \eqref{essentialchord}.
The degree remains nonzero.

\section{An explicit degree for pairs of opposite normals}\label{sec:even}

\subsection{Degenerating strips in general position}
We turn to origin-symmetric solutions. For dual data put $m=1$
and $AX=x$, and for chord data put $m=2$, $AX=x-y$.
In this part $\alpha>0$, $D=mn+\alpha$ and
\[
 J(K)=\int_{K^m}|AX|^\alpha\,dX .
\]
Thus $D$ is the dual index in the one-copy case and $n+s-1$
in the two-copy case. Write $S_J$ for the logarithmic support
variation of $J$, of total $DJ(K)$. On each radial ray the
boundary contributes to the normal of its unique active copy,
up to a null set. Indeed polar integration in $\mathbb R^{mn}$
writes $DJ$ as the integral of the radial function to the power
$D$ times the angular weight. Differentiating the active
support constraint gives the asserted variation, with
difference quotients controlled by the maximum log perturbation.
For any $N\ge n$ pairs of normals with every $n$ representatives
independent we will use the following observation.

\begin{lemma}\label{thin}
For solutions with exactly these normal pairs, normalize their
circumradii to one. Along a sequence with
$h_{K_j}(u_i)\to0$ for some $i$, and with every listed support
number convergent, each vanishing pair has limiting mass fraction
$m/D$.
\end{lemma}
\begin{proof}
The normal support is that of ordinary surface area measure.
For chords the integrated boundary weight is strictly positive,
and for dual curvature the same holds on the boundary.
Hence the bodies are precisely the intersections of the
corresponding slabs. This uses the standard reconstruction
from surface area support, which also follows by intersecting
those halfspaces and applying Minkowski's first inequality
to the resulting enlargement.

Write $I$ for the indices with vanishing supports. Then
$0<r=|I|\le n-1$, since $n$ of these slabs would force the
circumradius to vanish. Choose linear coordinates
$(y,z)$, $y_i=\langle u_i,x\rangle$ for $i\in I$, with inverse
$x=Ay+Bz$. Put $h_i=h_{K_j}(u_i)$ and set $y_i=h_i t_i$.
In $(t,z)$ coordinates the bodies have $|t_i|\le1$ and the
other constraints tend to
\[
        |\langle u_l,Bz\rangle|\le h_l^\infty,\qquad l\notin I.
\]
They define a bounded body $P$ with interior in $\R^{n-r}$.
The transformed sets are uniformly bounded, and their indicators
converge almost everywhere to those of $[-1,1]^r\times P$.
The same is true on each face $t_i=\pm1$ with its own area
measure, since the surviving constraints have nonzero
$z$ components. The weights converge uniformly on bounded
sets to $|Bz|^\alpha$ or $|B(z-z')|^\alpha$, independent
of the $t$ coordinates.

The volume and cone integrals gain the same Jacobian per copy.
In the limit the two faces in coordinate $t_i$ contribute
exactly one copy of the full integral, since each has support
one and the interval has length two. Summing over the $m$
copies and dividing by the total gives $m/D$. The denominator
after removing the Jacobian has a positive limit.
\end{proof}

Choose $N\ge n$ pairs of normals $\pm u_i$ such that any $n$
representatives are independent. In this section scale the
target pair masses $b_i>0$ to sum to $D$, the degree of $J$.
Assume $b_i\ne m$ for all $i$ and put $H=\#\{i:b_i>m\}$.

\begin{theorem}\label{degreeeven}
The absolute Brouwer degree of the map of slab widths modulo
scale to log variation masses of $J$, divided by $J$, is
\begin{equation}\label{binom}
       \begin{cases}
           1,&H=0,\\
           0,&1\le H<n,\\
           \binom{H-1}{n-1},&H\ge n .
       \end{cases}
\end{equation}
In particular, $H=0$ and $H\ge n$ guarantee a symmetric
solution. For almost every such vector of masses the number of
distinct symmetric shapes is at least the displayed value.
\end{theorem}

\begin{proof}
Put $K(h)=\{x:|\langle u_i,x\rangle|\le h_i\}$ for positive
$h$. Allow redundant slabs. Write $F_i(h)$ for the mass of
pair $i$ under $S_J(K(h))/J(K(h))$, zero for a redundant
nonfacial constraint. The sum is $D$. Use the coordinates
$\log h_i$ modulo constants, choosing representatives so that
the $n$th smallest $h_i$ is one. The representatives depend
continuously on the quotient coordinates. The bodies are
uniformly bounded since some $n$ independent widths are at
most one. Choose a constant $C>1$ so large that $h_i\ge C$
forces redundancy. We work on the open region $\max h_i<C$.

Along any sequence approaching the lower boundary $h_i=0$,
after passage to a subsequence all widths converge and at most
$n-1$ vanish. The proof of Lemma~\ref{thin} applies without
change for this fixed number $N$ of pairs and with redundant
constraints allowed. Indeed the remaining slab bounds are
positive and their restrictions to the complementary variables
span, so the limiting product has interior in the rescaled
coordinates. Hence $F_i\to m$ for each vanishing index.
At the upper boundary the corresponding component tends to zero
by the strict choice of $C$.

Define for $0\le h\le C$
\[
 f(h)=\begin{cases}m& h\le1,\\m(C-h)/(C-1)&h\ge1,\end{cases}
 \quad
 g(h)=\begin{cases}h& h\le1,\\(C-h)/(C-1)&h\ge1.\end{cases}
\]
Interpolate linearly from $F$ to
\[
  G_i=f(h_i)+\lambda g(h_i),\qquad
  \lambda=\frac{D-\sum_j f(h_j)}{\sum_j g(h_j)}.
\]
At least one coordinate equals one, so $\lambda$ is bounded.
Both maps have the same limits in the corresponding boundary
components. A solution cannot escape during the homotopy since
$b_i\notin\{0,m\}$. Thus the degrees agree, with codomain
the affine hyperplane of total $D$.

We may perturb the masses to be distinct without crossing
any forbidden hyperplane. At a preimage of $G$ just one
coordinate $h_j$ equals one and $b_j=m+\lambda$.
If $\lambda<0$, all masses are below $m$, and the $n-1$
indices below unit width have masses strictly above $b_j$.
Thus $b_j$ is the $n$th largest and there is exactly one
preimage for $H=0$. If $\lambda>0$, $b_j$ is the largest mass.
Choose any $n-1$ of the other $H-1$ masses above $m$ to have
width below one. Their widths are $(b_i-m)/\lambda$ and all
remaining widths except $h_j$ are $C-(C-1)b_i/b_j$.
The same formulas apply for negative $\lambda$ with the
previously specified choice. The sum constraint ensures the
formula for $\lambda$. This counts all preimages.

To check orientation use $\log(h_i/h_j)$, $i\ne j$, on the
domain and omit output coordinate $j$. For fixed $\lambda$
the diagonal derivative entries $d_i$ are $\lambda h_i$ below
unit width and $-(m+\lambda)h_i/(C-1)$ above. Accounting for
the variation of $\lambda$ multiplies the product of those
entries by $g(h_j)/\sum_i g(h_i)>0$, by the rank-one determinant
formula. The distinguished index $j$ is the same at every
preimage of this target and the number of negative factors is
fixed. Hence there is no cancellation and \eqref{binom} follows.

Finally $F$ is locally Lipschitz in the quotient coordinates.
To see this on a compact neighborhood of positive widths,
integrate each facet in its fixed tangent plane, translating
the plane by the corresponding width. The other slab
inequalities cut out a uniformly bounded region there. Changing
the widths by $\delta$ changes its indicator only in finitely
many strips of thickness $O(\delta)$, since no other direction
is parallel. The bodies themselves have the same estimate
for their symmetric differences. The single-body kernel is
smooth away from zero on each facet. For chords the integral
in the second variable of the absolute change from translating
the first argument by $\delta$ is $O(\delta)$ by local
integrability of the gradient of $|x|^\alpha$. Thus the facet
integrals and their normalization are locally Lipschitz.
Rademacher's theorem and the area formula exclude the images
of nondifferentiability points and singular differentials up to
a null set. At every remaining preimage the local degree is
$+1$ or $-1$ by linear approximation. Preimages are isolated,
hence finite by compactness, and for positive targets all slabs
are genuine facets. This proves the claimed count.
\end{proof}

For instance choose $N\ge n$ with $mN<D$. An open neighborhood
of equal pair masses has $H=N$. Almost every target there has
at least $\binom{N-1}{n-1}$ solutions. This grows without
bound at fixed dimension as the index is allowed to grow.

\section{Degree with dependent normals}\label{sec:degree}

For the rest of the paper use $q=D$ for the homogeneity of
either integral and write $M=J$. A pair has probability
$P_i=b_i/q$ in the notation of the preceding section. We
allow all dependencies among the normals. The hypothesis on
flats used below can exclude some masses covered by
Theorem~\ref{degreeeven}, even for independent subsets.

Consider now symmetric data with distinct unoriented lines
$v_1,\ldots,v_k$ spanning $\R^n$, with unit representatives
and positive pair masses $P_i$. Write $\beta_i=qP_i$ and
$\beta(S)=\sum_{i\in S}\beta_i$. A flat is a subspace spanned
by some of these lines. Use the poset
\[
 \mathcal H=\{E\text{ a flat}:0<\dim E<n,\
                          qP(E)>m\dim E\}
\]
ordered by inclusion. Its Euler characteristic is the
alternating sum over nonempty chains, a chain of length $j$
contributing $(-1)^{j-1}$. In particular $\chi(\varnothing)=0$.

For log widths $z\in W=\{z\in\R^k:\sum z_i=0\}$ put
\[
 K(z)=\bigcap_i\{|\langle x,v_i\rangle|\le e^{z_i}\},
 \qquad \Phi(z)=\log M(K(z))-\sum_i\beta_i z_i .
\]
This is $C^1$ even at disappearing facets: the radial maximum
over a finite set has almost everywhere unique active index,
and dominated convergence gives continuity of the first
derivatives. A zero of $\nabla\Phi$ realizes the prescribed
pair masses. Conversely any realizing body has just these
facet normals by equivalence to surface area measure and
is of this form up to scale.

\begin{theorem}[Degree of the negative gradient]\label{th:deg}
Suppose $qP(E)\ne m\dim E$ on all proper nonzero flats.
For all sufficiently large balls in $W$,
\begin{equation}\label{degree}
 \deg(-\nabla\Phi,\mathrm{ball},0)=1-\chi(\mathcal H).
\end{equation}
In particular a nonzero right side forces a solution. If
all solutions are nondegenerate, their number is at least
the absolute value of this integer.
\end{theorem}

\begin{proof}
We first compute which derivatives persist along an escaping
sequence. Order the coordinates increasingly and suppose a
prefix $S$ is separated from its complement by a gap tending
to infinity. Let $E$ be its span, $d=\dim E$. Then
\begin{equation}\label{prefix}
 \sum_{i\in S}\partial_i\log M(K(z))\longrightarrow
 \begin{cases}md&d<n,\\ q&d=n.\end{cases}
\end{equation}
If $d=n$ the remaining inequalities are eventually redundant.
Otherwise let $a=\max_{i\in S}e^{z_i}$,
$b=\min_{i\notin S}e^{z_i}$, so $a/b\to0$. The constraints
in $S$ alone cut out a body $D$ of radius at most $C_0 a$
in $E$, with $C_0$ depending only on the fixed directions.
The remaining constraints at $y\in D$ give a fiber $Z_y$ in
$E^\perp$. The central fiber $Z=Z_0$ contains the ball of
radius $b$ there and
\[
 (1-C_0a/b)Z\subset Z_y\subset(1+C_0a/b)Z .
\]
Uniformly for $y_1,\ldots,y_m\in D$, integration of the
weight over the product of these fibers gives
$(1+o(1))I_Z$, where $I_Z=\int_{Z^m}|AX|^\alpha\dd X$.
To see relative control, put $R=\max_Z|x|\ge b$.
Then $I_Z\ge c_0 R^\alpha |Z|^m$ by taking small homothetic
copies of $Z$ near opposite endpoints of a diameter (one
copy near an endpoint for $m=1$). The shells have relative
volume $o(1)$ and the change in weight is $o(R^\alpha)$ by
uniform continuity after rescaling by $R$.

Thus $M=(1+o(1))|D|^m I_Z$. In the boundary integral for
the $S$ facets one copy of $D$ is replaced by its boundary
with weight $y\cdot N_D(y)$. Its integral is $d|D|$ by
divergence. The same fiber estimate is uniform up to this
boundary and there are $m$ choices of copy. This proves
\eqref{prefix}, regardless of smaller gaps within $S$.

It is enough first to avoid $\beta(S)=m\dim E$ for all
nonempty nonspanning subsets $S$. To justify this perturbation,
suppose escaping zeros exist for $\beta^{(j)}\to\beta$.
After passing to a subsequence take a diverging gap in the
ordered coordinates. A spanning prefix is impossible by
\eqref{prefix} and positivity outside. For a nonspanning
prefix, any outside normal in its span has eventually
redundant constraint, contradicting positive limiting mass.
So the prefix contains its entire flat and \eqref{prefix}
contradicts nonresonance. This gives a common bounding ball
for the homotopy. The heavy flats are unchanged by a small
perturbation preserving total mass.

Subdivide $W$ into the cones of the coordinate orderings.
Their rays are
$w_S=-\ind_S+(|S|/k)\ind$ for nonempty proper $S$.
Define a continuous homogeneous piecewise linear function
$f$ by linearity on each cone and the ray values
\[
 f(w_S)=
 \begin{cases}
  \beta(S)-m\dim\operatorname{span}(S)&\dim\operatorname{span}(S)<n,\\
  \beta(S)-q&\text{otherwise}.
 \end{cases}
\]
Every ray value is nonzero. If $z_j/|z_j|\to\omega$ and
$|z_j|\to\infty$, each ray of the smallest face containing
$\omega$ corresponds to a diverging gap. By \eqref{prefix}
every limiting gradient of $\Phi$ pairs with each such ray
to give its $f$ value. The gradients are bounded because
the log moment derivatives are nonnegative and sum to $q$.

Here are details of the passage to a smooth link. Convolve
$f$ with a smooth compactly supported mollifier of radius
$\eta$ in $W$, restrict to the unit sphere of $W$ to get
$\varphi_\eta$, then extend by degree one homogeneity to
$g_\eta$. As $\eta\downarrow0$ and directions tend to $\omega$,
all limiting gradients of $g_\eta$ belong to the convex hull
of the gradients of incident cones. Indeed convolution has
this property, and radial correction tends to zero by
homogeneity of each incident piece. Every such gradient has
the same ray pairings just established. Consequently for
large radii and small $\eta$, the straight homotopy from
$-\nabla\Phi$ on the large sphere to $-\nabla g_\eta$ has
no zero. Otherwise a limit would have a zero pairing on a
ray with nonzero assigned value.

On the unit sphere, zero is a regular level of
$\varphi_\eta$ for small $\eta$, and its positive region
has the homotopy type of $\{f>0\}$ there. For detail, at
each zero $\omega$ of $f$ choose a signed incident-face
ray projected tangentially so that all incident gradients
pair positively with it. Projection does not change the
pairings there because $f(\omega)=0$. This strict inequality
holds in a neighborhood for each possible piece and for the
smooth approximations. A finite cover and a partition of
unity give a tangent field strictly increasing both functions
in a fixed band about zero, with speed bounded below.
Flowing to a small common positive $f$ level, leaving the
higher levels fixed, retracts both positive regions onto
the same closed superlevel of $f$. Piecewise linearity gives
the increase along the flow also at face crossings. If there
are no link zeros, uniform convergence suffices.

Perturb $\varphi_\eta$ slightly in $C^1$ to be Morse and
write it as $\varphi$. The preceding degree and link are
unchanged. For $r>0$ consider
$G(r,\omega)=r\varphi(\omega)-r^2/2$.
The degree of $-\nabla G$ on a small sphere is the one
sought, and on a large sphere it is one. The intervening
zeros occur at critical points of $\varphi$ with
$r=\varphi>0$. Their signs are the signs of the determinants
of $-\operatorname{Hess}_{S}\varphi$, since the negative
radial second derivative of $G$ is one. The sum is
$\chi(\{\varphi>0\})$ by Morse theory for $-\varphi$.
This also works for a zero-dimensional sphere by counting
positive points. Degree additivity gives one minus this sum.

Finally, radially identify the link with the simplicial
complex of chains of subsets, normalizing the coefficients
of the rays to sum to one. The positive region retracts
onto the subcomplex on positive rays by dropping coefficients
of vertices with negative value and renormalizing. The straight
interpolation to this normalized part stays positive. Closing a
positive subset under span preserves positivity and is an
increasing idempotent map above the identity. Its image is
the heavy-flat poset. Comparable order maps induce homotopic
maps of order complexes, as one sees by triangulating the
prism over each chain. This proves \eqref{degree}.
\end{proof}

of the poset. For general-position lines in
line is heavy for $b>1/2$. For general-position lines in
dimension $n$, if $H$ individual lines are heavy, the
positive complex retracts onto subsets of the heavy lines
of size at most $n-1$, excluding the empty set. Indeed
deleting light lines preserves positivity. This gives the
absolute degree $1$ for $H=0$ and
$\binom{H-1}{n-1}$ for $H>0$ whenever the hypotheses apply.

\subsection{A compactness lemma}\label{wall-sec}
For even probabilities $P_i$ tending weakly to $P$, assume
$P_i(E)\to P(E)$ on every subspace. Let $K_i$ be corresponding
symmetric solutions, normalized to circumradius one.
If some subsequence loses interior, then
$qP(E)=m\dim E$ for some nonzero proper subspace $E$.

To prove this, use John's theorem \cite{John} to write
$K_i=B_i L_i$ with $\mathbb B^n\subset L_i\subset
\sqrt n\,\mathbb B^n$. After passing to a subsequence
$L_i\to L$ and $B_i\to B$ with $B$ singular and nonzero.
Let $E=\ker B^T$, $F=\operatorname{im}B^T$.
The pushforward by $v\mapsto B_i^Tv/|B_i^Tv|$ is the
normalized normal law of $L_i$ for weight $|B_i AX|^\alpha$.
This follows by changing variables on all copies and
transforming supporting normals. The pushed laws converge
to the corresponding law of $L$ for $|B AX|^\alpha$.
Indeed the radial functions converge uniformly, the weights
converge uniformly on bounded sets, and normals converge
on rays hitting regular boundary points of $L^m$, a set of
full spherical measure.

Restrictions of $P_i$ to $E$ converge to $P|_E$ because any
limiting restriction is dominated by $P$ and has mass $P(E)$.
Pass to a further subsequence with $B_i^TE\to G$. The
limiting transformed law has a part of mass $P(E)$ on $G$
and the rest on $F$, by uniform convergence of the normal
maps away from $E$. This law has the same support as surface
area measure. For one copy a proper kernel is radially null,
and for two copies the integrated weight is strictly positive.
Thus its support spans, so $F$ and $G$ are complementary.
The supporting halfspaces with these normals determine $L$
\cite{Sch}, giving a product in $G^\perp\oplus F^\perp$.
The weight is constant along $F^\perp=\ker B$. Stretching
this factor by $e^t$ multiplies the integral by
$e^{tm\dim E}$ and changes log support at speed one on $G$
and zero on $F$. Taking the first variation gives the claimed
identity. This proves compactness in the absence of resonance.

\subsection{A finite order complex for arbitrary even laws}

For $0<\tau<m$ let $\mathcal R_\tau(P)$ be the collection of
proper nonzero subspaces $E$ such that
\begin{equation}\label{robust}
 qP(E\setminus D)\ge\tau
             \qquad\text{for every proper subspace }D<E .
\end{equation}
Write $\mathcal H_\tau(P)$ for those members with
$qP(E)>m\dim E$. We use $\tau=m/2$.

\begin{corollary}\label{cor:borel}
For an even probability spanning $\R^n$, the poset
$\mathcal H_{m/2}(P)$ is finite. If $qP(E)\ne m\dim E$
for every proper nonzero subspace and
$\chi(\mathcal H_{m/2}(P))\ne1$, a symmetric solution exists.
\end{corollary}
\begin{proof}
There are finite even laws $P_j$ converging weakly to $P$
with $\sup_E|P_j(E)-P(E)|\to0$ over all subspaces.
Here is an elementary construction. Remove all positive-mass
lines, then all positive-mass planes of the remainder, and
so on, including the final ambient space. At each step
distinct subspaces intersect in sets of remaining mass
zero, so there are at most countably many pieces. Each
piece charges no proper subspace of its own span. Keep a
finite collection with arbitrarily small discarded mass.
Approximate each normalized piece by many equally weighted
antipodal pairs in general position within its span, weakly.
Independent samples achieve both properties almost surely,
since any proper subspace there is null. A subspace missing
the full span contains at most $\dim E'-1$ sample pairs
from a piece of span $E'$, whereas one containing the span
gets the exact mass. The discarded mass costs at most its
total. This proves the assertion. In particular every
$E\in\mathcal R_\tau(P)$ is spanned by points from one
fixed sufficiently close finite approximation: otherwise
its intersection with the sample spans a violating $D$.
This proves finiteness for any fixed $\tau>0$.

Write $e(E)=qP(E)-m\dim E$. This function is supermodular:
$e(E+F)+e(E\cap F)\ge e(E)+e(F)$. In each heavy subspace
$E$ take the smallest maximizer $D(E)$ of $e$ among
subspaces of $E$, including zero. A maximum exists by upper
semicontinuity on each Grassmannian. Intersections of
maximizers maximize, so a minimum-dimensional maximizer is
contained in all others. Supermodularity applied to
$D(E),D(F)$ for $E\subset F$ shows $D(E)\subset D(F)$.
The map is idempotent and $D(E)\subseteq E$. Every proper
subspace of $D(E)$ has strictly smaller excess, so $D(E)$
satisfies \eqref{robust} even with threshold $m$ and is
heavy.

For large $j$, the heavy-flat complex for $P_j$ can be
retracted by this map for $P_j$ onto the same image as the
complex of heavy members of the \emph{fixed} finite
$\mathcal R_{m/2}(P)$ evaluated with $P_j$. Indeed every
member of the fixed collection is a flat of $P_j$, and
all the images for $P_j$ belong to the fixed collection
by the uniform estimate. Thus the two Euler characteristics
agree. The latter is eventually $\chi(\mathcal H_{m/2}(P))$
by nonresonance. Perturb the finite positive weights by
vanishing total variation if needed to avoid all resonances
of their finite flats. The approximations still span and
have all the preceding properties. Theorem~\ref{th:deg}
gives solutions. Their John maps cannot have a singular
limit by Section~\ref{wall-sec}, since the subspace masses
converge uniformly. Passing to a full-dimensional limit
gives a solution.
\end{proof}

\par\medskip
\noindent\textbf{Use of AI.}
OpenAI Codex was used extensively for literature searches,
mathematical exploration, argument development and writing.
AI generated substantial parts of the mathematics and text
under human direction. Parts of this work have been checked
and understood by a human. This preprint has not undergone
independent peer review or formal verification.

\end{document}